\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Peaceable queens with many armies},pdfauthor={Reperta Laboratory, Jehu Lara}}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}\newtheorem*{remark}{Remark}
\newcommand{\Z}{\mathbb Z}
\title{Peaceable queens with many armies}
\author{Reperta Laboratory \and Jehu Lara}
\date{28 December 2026\\[2pt]{\small Preprint, version 1.0}}
\begin{document}
\maketitle
\begin{abstract}
Let $a_K(n)$ be the largest $m$ such that $K$ armies of $m$ queens each can be placed on an $n\times n$ board with no two queens of different armies on a common row, column or diagonal. Jubin observed that $\tfrac12 (n/K)^2\lesssim a_K(n)\lesssim (n/K)^2$. We show that $a_K(n)\sim (n/K)^2$ if $\gcd(K,6)=1$, and that $\limsup a_K(n)/n^2<1/K^2$ if $\gcd(K,6)>1$. If $\gcd(K,6)=1$ and $n=Kt+s$ with $0\le s<K$, then $a_K(n)=t^2$ for $s<K/2$ and $a_K(n)=t^2+t$ for $s\ge(2K-1)/3$; for five armies this covers every $n$. A computer search gives $a_7(18)=5$. We also show $\liminf a_8(n)/n^2\ge 1/80$.
\end{abstract}

\medskip

\noindent\fbox{\parbox{0.965\textwidth}{\small\textbf{How this was written and checked.} The statements, proofs, programs and text were produced by an AI system (Anthropic Claude) under the direction of the second author. The same session that wrote the proofs read them again and looked for gaps; this is not an independent review. \textbf{No person has checked the proofs}, and they are not formalised.}}

\section{Introduction}
For two armies this is the peaceable queens problem \cite{A250000}, whose density $7/48$ was determined recently \cite{Davies}. For more armies, O'Dwyer \cite{ODwyer1} drew configurations of regions in the unit square with army areas $\frac1{20}$ for $K=4$ and about $0.0718$, $0.0312$, $0.0211$, $0.0149$, $0.0115$ for $K=3,5,6,7,8$ (the value for $K=5$ with a contribution of Jubin), and tabulated computer-found values for boards with $n\le 20$ \cite{ODwyer2}. The problem with any number of armies was also a benchmark of the MiniZinc Challenge 2022 \cite{MiniZinc}. Jubin \cite{A306954} noted the upper bound $(n/K)^2$, which uses only rows and columns, and an asymptotic lower bound of half that size. O'Dwyer \cite{ODwyer2} also noted that the good solutions for $(n,K)=(10,5)$ and $(14,7)$ are tessellations of toroidal solutions of the $K$ queens problem. We show that these tessellations are optimal, and that asymptotically they are the only way to reach Jubin's bound. We have not found these results in the literature. In particular (see the proof of Theorem~\ref{conv}) the best density is then not reached by solid regions: for $K=5$ it is $1/25=0.04$, not $0.0312$.

Rows and columns are numbered $0,\dots,n-1$. Write $n=Kt+s$ with $0\le s<K$.

\section{Upper bound and tessellations}
\begin{proposition}\label{ub}
$a_K(n)\le \bigl\lfloor \tfrac14\lfloor 2n/K\rfloor^2\bigr\rfloor$. That is, $a_K(n)\le t^2$ if $2s<K$, and $a_K(n)\le t^2+t$ if $2s\ge K$.
\end{proposition}
\begin{proof}
Let army $k$ occupy $r_k$ rows and $c_k$ columns. Different armies share no row and no column, so $\sum_k (r_k+c_k)\le 2n$, and some army has $r_k+c_k\le\lfloor 2n/K\rfloor$. Its size is at most $r_kc_k\le\lfloor (r_k+c_k)^2/4\rfloor$. Finally $\lfloor 2n/K\rfloor$ is $2t$ or $2t+1$.
\end{proof}
\begin{theorem}\label{exact}
Let $\gcd(K,6)=1$ and $n=Kt+s$ with $0\le s<K$. Then $a_K(n)\ge t^2$, and
\[
a_K(n)=\begin{cases}t^2&\text{if } s<K/2,\\ t^2+t&\text{if } s\ge(2K-1)/3.\end{cases}
\]
Hence $a_K(n)/n^2\to1/K^2$. For $K=5$ the two cases cover every $n$; for $K=7$ only $s=4$ is left, and for $K=11$ only $s=6$.
\end{theorem}
\begin{proof}
Fix an integer $b$ and let army $k\in\Z_K$ occupy the squares $(i,j)$ with $i\equiv k$ and $j\equiv 2k+b \pmod K$. On these squares $i,\ j,\ i-j,\ i+j$ are congruent to $k$, $2k+b$, $-k-b$, $3k+b$. Since $1,2,-1,3$ are units mod $K$, each residue determines $k$, so different armies share no line. Army $k$, $0\le k<K$, has $t+1$ rows if $k<s$ and $t$ otherwise, and $t+1$ columns if $(2k+b)\bmod K<s$ and $t$ otherwise. So each army has at least $t^2$ queens, and the first case follows from Proposition~\ref{ub}.

Let $s\ge(2K-1)/3$ and take $b=-2s$. If $k\ge s$ then $0\le 2k-2s\le 2(K-1-s)<s$, because $3s>2K-2$. So army $k$ has $t+1$ columns, while the armies with $k<s$ have $t+1$ rows. Every army has at least $t(t+1)$ queens, which is the bound of Proposition~\ref{ub}, since $2s\ge K$. (For $K=1$ there is nothing to prove.)
\end{proof}
For $n=5,\dots,20$ the formula gives $1,1,1,2,2,4,4,4,6,6,9,9,9,12,12,16$. These are exactly the values found by search in \cite{ODwyer2}, which are therefore optimal. For seven armies and $7\le n\le20$ the theorem and Proposition~\ref{ub} show in the same way that all values in \cite{ODwyer2} are optimal, except possibly $n=18$, where the table has $5$ and the bound is $6$. That value is also right.
\begin{proposition}[computer-assisted]\label{seven}
$a_7(18)=5$. So $a_7(n)$ is known for all $n\le24$.
\end{proposition}
\begin{proof}
A placement with seven armies of five is in the table of \cite{ODwyer2}, and we checked one. Suppose every army has at least six queens. Then $r_kc_k\ge6$ gives $r_k+c_k\ge5$, and $\sum(r_k+c_k)\le36$, so at least six armies have $\{r_k,c_k\}=\{2,3\}$ and fill all six squares of $R_k\times C_k$. An exhaustive search over the $249\,696$ such grids that can occur (those that leave $20$ diagonals of each direction for five others) finds no six that share no line and leave six squares for the seventh army on unused lines.
\end{proof}

\begin{proposition}
For every $K\ge1$ and all $n$, $a_K(n)\ge\lfloor n/(K+3)\rfloor^2$. Hence $K^2\liminf_n a_K(n)/n^2\to1$ as $K\to\infty$.
\end{proposition}
\begin{proof}
One of $K,K+1,K+2,K+3$ is coprime to $6$. Use Theorem~\ref{exact} for it and discard armies.
\end{proof}

\section{The converse}
\begin{theorem}\label{conv}
If $\gcd(K,6)>1$ then $\limsup_{n\to\infty} a_K(n)/n^2<1/K^2$.
\end{theorem}
The proof uses a robust form of Freiman's $3k-4$ theorem. For $\Gamma\subset A\times B$ put $A+_\Gamma B=\{a+b:(a,b)\in\Gamma\}$.
\begin{theorem}[Shao--Xu {\cite[Theorem 1.1]{ShaoXu}}]\label{sx}
Let $\varepsilon>0$, let $A,B\subset\Z$ with $|A|=|B|=N\ge\max\{3,2\varepsilon^{-1/2}\}$, and let $|\Gamma|\ge(1-\varepsilon)N^2$. If $|A+_\Gamma B|<(1+\theta-11\varepsilon^{1/2})N$, $\theta=\frac{1+\sqrt5}2$, then there are arithmetic progressions $P,Q$ with the same common difference and sizes at most $|A+_\Gamma B|-(1-5\varepsilon^{1/2})N$ such that $|A\cap P|,|B\cap Q|\ge(1-\varepsilon^{1/2})N$.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{conv}]
Suppose $\limsup a_K(n)/n^2=1/K^2$; it cannot be larger. Then there are boards with $n\to\infty$ on which every army has at least $(1-o(1))n^2/K^2$ queens. We derive $\gcd(K,6)=1$. All $o(\cdot)$ are along this sequence, with $K$ fixed. Put $N=n/K$.

\emph{Rows and columns.} Let $R_k,C_k$ be the sets of rows and columns used by army $k$. From $|R_k||C_k|\ge(1-o(1))N^2$ we get $\frac12(|R_k|+|C_k|)\ge(1-o(1))N$, while the sum of these over $k$ is at most $KN$. So $|R_k|+|C_k|=(2+o(1))N$ for each $k$, and with the bound on the product, $|R_k|,|C_k|=(1+o(1))N$. Army $k$ fills all but $o(N^2)$ squares of $R_k\times C_k$, and the $R_k$, and likewise the $C_k$, cover all but $o(n)$ of $\{0,\dots,n-1\}$.

\emph{Diagonals.} Let $D_k$ and $S_k$ be the sets of values of $i-j$ and $i+j$ on army $k$. Remove $o(N)$ elements from $R_k$ or $C_k$ so that they have equal size, and apply Theorem~\ref{sx} to $R_k$ and $-C_k$ with $\Gamma$ given by army $k$ and $\varepsilon\to0$. If the hypothesis on the sumset fails then $|D_k|>2.6N$ for large $n$. Otherwise $P$ has at least $(1-o(1))N$ elements and at most $|D_k|-(1-o(1))N$, so in all cases $|D_k|\ge(2-o(1))N$. The same holds for $S_k$. The $D_k$ are disjoint subsets of a set of $2n-1<2KN$ integers, so $|D_k|=(2+o(1))N$ for every $k$, the hypothesis does hold, and the $D_k$ cover all but $o(n)$ of $[-(n-1),n-1]$. The same count applies to the $S_k$ and $[0,2n-2]$.

So there are progressions $P_k,Q_k$ with a common difference $q_k$ and $(1+o(1))N$ elements each that agree with $R_k$ and $C_k$ up to $o(N)$ elements. We may take $q_k\ge1$. Since $P_k$ contains $(1-o(1))N$ elements of an interval of length $n=KN$, we have $(1-o(1))N\le KN/q_k+1$, so $q_k\le K$ for large $n$. All but $o(N^2)$ squares of army $k$ lie in $P_k\times Q_k$. Applying the lower bound just proved to those squares, all but $o(N)$ elements of $D_k$ lie in $P_k-Q_k$, which has $(2+o(1))N$ elements; so $D_k$ agrees with $P_k-Q_k$ up to $o(N)$ elements. Likewise the sums of these squares lie in $P_k+Q_k$, which also has $(2+o(1))N$ elements, so $S_k$ agrees with $P_k+Q_k$ up to $o(N)$ elements, with the same $P_k$ and $Q_k$.

\emph{Second moments.} Pass to a subsequence with $q_k$ constant. Put the board in $[-\frac12,\frac12]^2$ by $x=i/n-\frac12$, $y=j/n-\frac12$. Let $\ell_k=q_k/K\le1$ be the limit length of $P_k$ and $Q_k$, and let $x_k,y_k$ be their centres. After division by $n$, counting measure on $R_k$ is close to the measure of mass $\frac1K$ uniform on the interval with centre $x_k$ and length $\ell_k$; that on $D_k$ is close to the measure of mass $\frac2K$ uniform on the interval with centre $x_k-y_k$ and length $2\ell_k$; similarly for $C_k$ and $S_k$. Changing $o(n)$ elements changes second moments by $o(1)$. Since the $R_k$ and the $C_k$ almost cover $[-\frac12,\frac12]$, and the $D_k$ and the (centred) $S_k$ almost cover $[-1,1]$, comparing second moments gives
\begin{align*}
\sum_k\tfrac1K\Bigl(x_k^2+y_k^2+\tfrac{\ell_k^2}{6}\Bigr)&=\tfrac1{12}+\tfrac1{12}+o(1),\\
\sum_k\tfrac2K\Bigl((x_k-y_k)^2+(x_k+y_k)^2+\tfrac{2\ell_k^2}{3}\Bigr)&=\tfrac23+\tfrac23+o(1).
\end{align*}
Dividing the second line by $4$ and subtracting the first gives $\frac1{6K}\sum_k\ell_k^2=\frac16+o(1)$. As $\ell_k\le1$ is constant, $\ell_k=1$, that is, $q_k=K$ for all $k$.

\emph{Residues.} So $R_k$ agrees up to $o(N)$ elements with one residue class $\rho_k$ mod $K$, and $C_k$ with one class $\kappa_k$. A class has $(1+o(1))N$ elements in the board and the $R_k$ are disjoint, so the $\rho_k$ are distinct, and so are the $\kappa_k$. In the same way $D_k$ agrees with the class $\rho_k-\kappa_k$ in $[-(n-1),n-1]$, which has $(2+o(1))N$ elements, so the $\rho_k-\kappa_k$ are distinct mod $K$, and so are the $\rho_k+\kappa_k$. This is a toroidal solution of the $K$ queens problem, and by P\'olya \cite{Polya} it forces $\gcd(K,6)=1$. We recall the argument. All sums are mod $K$, and each of $\rho,\kappa,\rho-\kappa,\rho+\kappa$ runs over $\Z_K$. With $\Sigma_1=\sum_{x\in\Z_K}x=K(K-1)/2$ we get $\Sigma_1\equiv\Sigma_1-\Sigma_1\equiv0$, so $K$ is odd. With $\Sigma_2=\sum x^2=K(K-1)(2K-1)/6$, summing $(\rho-\kappa)^2+(\rho+\kappa)^2=2\rho^2+2\kappa^2$ gives $2\Sigma_2\equiv4\Sigma_2$, so $K\mid 2\Sigma_2=K(K-1)(2K-1)/3$, so $3\mid(K-1)(2K-1)$ and $3\nmid K$.
\end{proof}
\begin{remark}
The statement is asymptotic. For $n=K\ge4$ one has $a_K(K)=1=(n/K)^2$ for every $K$, by the ordinary $K$ queens problem.
\end{remark}

\section{Eight armies}
\begin{proposition}
$\liminf a_8(n)/n^2\ge 1/80$.
\end{proposition}
\begin{proof}
O'Dwyer \cite{ODwyer1} gave a four-army configuration with four regions of area $\frac1{20}$ in the unit square. The one used here has the same areas, and no line meets two of its regions. In our normalisation (rows downwards, side $10$) the lines of armies $A,B,C,D$ are, by unit intervals,
\[
\begin{array}{ll}
\text{rows }[0,10]:& \mathtt{AABBBCCCDD}\\
\text{columns }[0,10]:& \mathtt{CCAAADDDBB}\\
i-j\in[-10,10]:& \mathtt{DABBBBAAAADDDDCCCCCC}\\
i+j\in[0,20]:& \mathtt{DAAAAACCCCBBBBDDDDBD}
\end{array}
\]
and army $X$ occupies the points all of whose four lines are labelled $X$; each occupies $20$ of the $400$ triangles cut out by these lines. Put this pattern on the squares with $i+j$ odd, and its mirror image $j\mapsto 10-j$, with new armies $A',B',C',D'$, on the squares with $i+j$ even. Squares of different colour share no diagonal. To separate rows and columns, let $A,B$ use only even rows and $C,D$ only odd rows, while $A',B'$ use odd rows and $C',D'$ even rows. The parity of the row and the colour of the square determine the parity of the column. The pattern and its mirror image have the same rows for $X$ and $X'$, and different rows otherwise; $X$ and $X'$ have rows of opposite parity. For columns, $A'$ meets the columns $[5,8]$ of $D$, $D'$ those of $A$, and $B',C'$ those of $C,B$ respectively. The columns of $A,B$ are odd and those of $C,D$ even, while those of $A',B'$ are odd and those of $C',D'$ even, so in each of these pairs the parities differ. Each army occupies a quarter of the squares in a region of area $\frac1{20}$, up to $O(n)$.
\end{proof}

\section*{Computation}
The programs are in the directory \texttt{anc}. One checks the constructions of Theorem~\ref{exact} for eleven values $K\le35$ and $t\le3$, and another the eight-army configuration for seven values $n\le400$, by listing the queens and testing every line. The exhaustive search for Proposition~\ref{seven} was done by two programs that work differently. The first filters the list of grids and branches on the line that has the fewest candidates; the second builds each grid row by row. Both found no solution. On the smaller cases $K=5$, $n=8$ and $n=9$ with armies of two and no limit on the lines left for the last army, they give the same counts of solutions, $1052$ and $298\,780$. No other proof uses a computation.

\end{document}